\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[letterpaper,top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{enumitem,booktabs,array}
\usepackage[T1]{fontenc}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue,
  pdftitle={A finite FOLDS characterization of triequivalence},
  pdfauthor={Zhenyu Sun}]{hyperref}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defi}[thm]{Definition}
\newtheorem{ex}[thm]{Example}

\newcommand{\id}{\mathrm{id}}
\newcommand{\Set}{\mathbf{Set}}
\newcommand{\cov}{\twoheadrightarrow}
\newcommand{\weak}{\simeq_{\mathrm{tri}}}
\newcommand{\sat}[1]{#1^{\sharp}}
\newcommand{\bigL}{L_{\mathrm{all}}}
\newcommand{\smallL}{L_3}
\newcommand{\tcell}{\Rrightarrow}
\newcommand{\acell}{\Rightarrow}
\newcommand{\dcomp}{\mathbin{\cdot}}
\newcommand{\term}[1]{\lvert #1\rvert}
\newcommand{\Of}{\mathsf O}
\newcommand{\Af}{\mathsf A}
\newcommand{\Cf}{\mathsf C}
\newcommand{\Df}{\mathsf D}
\newcommand{\Gl}{\mathcal U}
\newcommand{\coSp}{\mathsf{Cov}}
\newcommand{\loSp}{\mathsf{Span}}
\newcommand{\nat}{\mathsf n}

\title{A finite FOLDS characterization of triequivalence}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We characterize triequivalence of small tricategories by Makkai's span equivalence in first-order logic with dependent sorts (FOLDS). Our interpretation uses at most thirty kinds and thirty-nine relations. A span of strict covers realizes the action of a given triequivalence on every cell. Conversely, the functor laws recover equality of parallel top cells and determine a quotient of the globular part of a logical span. We obtain a characterization of invariant formulas with globular parameters and a polynomial bound on witnesses for matching finite diagrams between finite tricategories. We determine the complexity of recognizing invariant sentences and show that no decision procedure separates them from sentences with a finite counterexample to invariance. For algebraic tricategories, interpretation on spans has a left adjoint when all formal boundaries are allowed. A finite example rules out such an adjoint for our thirty-kind vocabulary.
\end{abstract}
\begingroup
\fontsize{10}{11.5}\selectfont
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:scope}

Consider two composable arrows~$f,g$ and a third arrow~$h$ with the endpoints of their composite. A trihomomorphism~$F$ gives a comparison from~$Fg\otimes Ff$ to~$F(g\otimes f)$. Even if~$h=g\otimes f$, there is no reason for~$Fh$ to equal~$Fg\otimes Ff$. A language intended to describe tricategories up to triequivalence must make room for the comparison. It must also distinguish different comparisons of the same arrows, since a coherence law can compare pastings built from them.

Makkai asked how his logical description of equivalence extends to higher categories and singled out tricategories as a concrete case~\cite[pp.~9--10]{Mak}. For bicategories his interpretation retains the isomorphisms witnessing a composite with prescribed value~\cite[\S7, pp.~81--83]{Mak}. In dimension three a witness to composition is itself a~$2$-cell. The question is which further witnesses and equations suffice to retain coherence. We show that one can read them off from the component types and laws of a single biased trihomomorphism.

\begin{thm}\label{th:main}
For each presentation in Section~\ref{sec:present} there is a finite FOLDS vocabulary~$\smallL$ and a first-order interpretation~$T\mapsto\sat T$ natural for strict maps. The vocabulary has at most~$30$ kinds of grades~$0$ through~$3$ and at most~$39$ relations of grade~$4$. For small tricategories
\begin{equation}\label{eq:main}
 A\weak B\quad\Longleftrightarrow\quad
 \sat A\sim_{\smallL}\sat B\,.
\end{equation}
Here~$A\weak B$ means that a triequivalence~$A\to B$ exists. More generally, let~$a,b$ be assignments in~$A,B$ of the same finite globular diagram~$X$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item The assignments match in a logical span, $(\sat A,a)\sim_{\smallL}(\sat B,b)$.
\item A span of strict covers~$A\xleftarrow{p}R\xrightarrow{q}B$ carries an assignment~$z$ of~$X$ with~$pz=a$ and~$qz=b$.
\item There is a zigzag of triequivalences joining~$(A,a)$ and~$(B,b)$, each carrying the indicated assignment exactly in its direction.
\end{enumerate}
The result holds for Gordon--Power--Street tricategories and for algebraic tricategories, with arbitrary or normal unit selectors. The interpretation uses no choice of adjoints.
\end{thm}

A finite globular diagram is a finite list of cell variables together with their sources and targets, subject to the globular identities. It can, for instance, name two parallel~$2$-cells and three~$3$-cells between them. No composition law is imposed on the named cells. This distinction explains the zigzag in the statement. Two object slots can have equal labels at one end of a span and distinct labels at the other. A single map in the first direction cannot separate those labels.

\paragraph{How the two implications work.}
For the forward implication we need strict maps surjective through dimension two and bijective in dimension three, always with prescribed boundary. In Section~\ref{sec:cover} we use paths in a Gray-category to construct such maps. An auxiliary strict~$3$-category supplies separate labels for individual cells. This allows the span to realize the given action of~$F$ on the entire globular set at once.

For the converse, the apex of a logical span need not have composition. Sections~\ref{sec:syntax} and~\ref{sec:finite} describe how to index a sort by the two formal ends of a comparison. The functor laws force the paired images of the top cells at each boundary to form the graph of a bijection. In Section~\ref{sec:detect} we use this graph to lift the structure from one endpoint and transfer a trihomomorphism to the other.

\paragraph{Invariance and reconstruction.}
The statement with parameters is motivated by Makkai's augmented bicategories~\cite[\S7(7)--(9), pp.~88--89]{Mak}. Related invariance results include Verdugo's treatment of double biequivalences of equipments~\cite[Corollary~7.16]{Ver} and the homotopy languages of Bardomiano Mart\'inez and Henry~\cite[Theorem~2.38 and \S3.2]{BH}. Subramaniam and Shulman~\cite{SS} describe a passage from generalized algebraic theories to FOLDS preserving the category of models. The question here is which logical spans capture a prescribed weak equivalence of models. Our characterization of matching assignments gives a converse to invariance. By Makkai's general invariance theorem, every ordinary first-order formula invariant along triequivalences in a finite globular context is expressible over~$\smallL$ without built-in equality. Section~\ref{sec:end} proves this claim and determines the complexity of recognizing invariant sentences. Section~\ref{sec:all} distinguishes the existence of a span from the problem of realizing every entry of a specified span. Admitting all formal boundaries gives a left adjoint to interpretation on spans. A three-element monoid shows why this fails for the particular finite vocabulary constructed here.

\section{Strict covers with prescribed cells}\label{sec:cover}

A triequivalence may send several arrows to the same arrow and preserve a composite only up to equivalence. We will replace it by a span of strict maps while keeping track of the image of \emph{each} cell. This allows us to transport the values of free variables simultaneously.

\subsection{Conventions and lifting}\label{sec:present}

Write~$f:x\to y$, $\alpha:f\acell g$ and~$\Gamma:\alpha\tcell\beta$. We use~$\otimes$ for tricategorical composition, $\circ$ for composition along a common arrow and~$\dcomp$ for composition along a common~$2$-cell, all in right-to-left order. We write~$\Gl T$ for the underlying globular set of~$T$. A globular map preserves sources and targets only. All tricategories are small. We work in ZFC except where we specify ZF.

We use the biased definition of Gordon, Power and Street (GPS)~\cite{GPS}, with the directions specified in~\cite[Definition~3.1.2 and Remarks~3.1.4--3.1.6]{Gur}. Thus
\begin{equation*}
 a_{h,g,f}:(h\otimes g)\otimes f\acell h\otimes(g\otimes f)\,,\qquad
 \ell_f:I_y\otimes f\acell f\,,\qquad
 r^+_f:f\acell f\otimes I_x\,.
\end{equation*}
The unit selector~$I_x:\mathbf 1\to T(x,x)$ may be a weak homomorphism of bicategories. We distinguish its value~$I_x$ on the object from its value~$i_x:I_x\acell I_x$ on the unique arrow. Its unit comparison is~$\phi_x:1_{I_x}\tcell i_x$. In the normal convention~$i_x=1_{I_x}$ and~$\phi_x$ is an identity. The composition constraint of the selector is then the local unitor, as follows from the pseudofunctor unit law.

In the \emph{algebraic} presentation the structural pseudonatural equivalences have specified adjoint equivalence data. In particular~$r^+$ is the right adjoint denoted~$r^\bullet$ in~\cite{Gur}. In the \emph{GPS} presentation we retain~$a,\ell,r^+$, including their pseudonaturality cells, and the modifications~$\pi,\mu,\lambda,\rho$. We call these the direct data, together with the local bicategories, composition and unit selectors. The structural pastings use precisely the indicated directions. The comparison of the two presentations in~\cite[\S\S3.2 and~3.4]{Gur} also applies to trihomomorphisms.

Here and below a trihomomorphism is strong. It has local pseudofunctors, pseudonatural equivalences for composition and units, and invertible coherence modifications. A pseudonatural transformation is an equivalence in the functor bicategory if and only if its components are equivalences, and it can then be equipped with an adjoint equivalence structure~\cite[Propositions~6.2.16 and~6.2.4]{JY}. Concretely, choose component adjoint inverses and take mates of the inverse naturality isomorphisms to obtain the reverse transformation~\cite[proof of Lemma~1.7 and Theorem~1.9]{Adj}. For a prescribed right adjoint, reverse the adjunction using the inverse counit and inverse unit. Thus a GPS trihomomorphism can be expanded between any chosen algebraic expansions of its endpoints. Its action on cells stays fixed.

Recall that a~$1$-cell is a \emph{biequivalence} if it has a weak inverse with both composites equivalent to the respective units in the local bicategories. A trihomomorphism is a \emph{triequivalence} if it is essentially surjective up to biequivalence on objects and induces a biequivalence of each hom-bicategory~\cite[Definitions~4.4.1, 4.4.3 and~4.4.4]{Gur}. This last condition means essential surjectivity up to equivalence on arrows at fixed objects and an equivalence of categories at each fixed pair of parallel arrows. Composites of triequivalences are triequivalences. Indeed their local maps compose, and the comparison equivalences carry weak inverse data to weak inverse data. The action of a composite on globular sets is ordinary composition~\cite[\S4.1]{Gur}.

\begin{defi}\label{def:cover}
A \emph{strict map} preserves the operations and structural cells of the chosen presentation literally. A \emph{strict cover}~$p:R\cov A$ is a strict map surjective on objects such that for each boundary in~$R$ the induced map on cells with that boundary is surjective in dimensions~$1,2$ and bijective in dimension~$3$.
\end{defi}

A boundary for arrows is an ordered pair of objects. In higher dimensions it is a parallel pair of cells one dimension lower. Every strict map underlies a trihomomorphism with strict local action, identity comparison equivalences and canonical coherence isomorphisms for the modifications~\cite[Definition~3.3.3 and Remark~3.3.5]{Gur}. In particular, every strict cover is a triequivalence. We compose strict maps as maps of structures~\cite[Definition~3.1]{Gar}. This avoids requiring literal equality of the comparison data of two successively composed weak identity homomorphisms.

\begin{lem}\label{lem:section}
For an algebraic strict cover~$p:R\cov A$, every globular section of~$\Gl p$ extends to a trihomomorphism~$J:A\to R$ that is a triequivalence. A globular section prescribed on any subglobular set of~$\Gl A$ extends to such a section on all of~$\Gl A$.
\end{lem}
\begin{proof}
Fill in the missing cells by increasing dimension, using surjectivity at the already chosen boundaries and uniqueness at the top. For a fixed section, lift the comparison components of the identity trihomomorphism, and their specified reverses, along~$p$. For instance the compositor lifts~$1_{g\otimes f}$ from~$Jg\otimes Jf$ to~$J(g\otimes f)$. Its projection has these endpoints because~$p$ is strict.

All remaining components, including local functor constraints, pseudonaturality, adjunction cells and modifications, are~$3$-cells. Lift the identity data uniquely at their prescribed boundaries. Lift inverses in the same way. Each law is an equality of parallel~$3$-cells whose projection holds, so it follows by injectivity.

Two objects over the same object are biequivalent. Lift the unit arrows in both directions, then the equivalences from their composites to the units, including weak inverses and the invertible~$3$-cells for the two inverse laws. The latter are invertible by unique lifting. The same lifting of an identity equivalence relates parallel arrows with the same image, and lifting an identity isomorphism relates parallel~$2$-cells with the same image. Comparing each cell with the selected lift of its image at the selected boundary gives the three essential surjectivities for~$J$. On each top hom-set its action is inverse to the corresponding bijection for~$p$.
\end{proof}

From now until the end of the section we first work algebraically. Strict covers compose and are stable under pullback along strict maps. In fact the pullback has pairs of cells with equal images, and all operations and specified adjoint data are componentwise. To lift over a fixed boundary, keep the given component and lift its image on the opposite side. Uniqueness holds at the top. Consequently spans of strict covers compose by pullback, also when they carry specified globular maps into their apices.

\subsection{Normalizing the unit selectors}

The replacement used below is defined for normal unit selectors. We first show that a change of selector can be made by a span that retains every cell, including automorphisms of the identity~$2$-cell. Merely replacing~$i_x$ by~$1_{I_x}$ in the list of operations would leave the pseudonaturality cells of the unitors with the wrong data.

\begin{lem}\label{lem:normalize}
Every algebraic tricategory~$T$ admits a normal-selector structure~$T^{\mathrm n}$ on the same globular set and a span of strict covers
\begin{equation*}
 T\xleftarrow{p}D\xrightarrow{q}T^{\mathrm n}
\end{equation*}
with a common globular section. For finite~$T$, the apex is finite.
\end{lem}
\begin{proof}
Keep objects and arrows. A~$2$-cell of~$D$ is a triple
$z=(\alpha,\beta,\xi_z:\alpha\cong\beta)$ with~$\alpha,\beta$ parallel in~$T$. A~$3$-cell from~$z$ to~$z'$ is a commutative square, with sides~$\Gamma:\alpha\tcell\alpha'$ and~$\Delta:\beta\tcell\beta'$ related by
\begin{equation}\label{eq:square}
 \Delta=\xi_{z'}\dcomp\Gamma\dcomp\xi_z^{-1}\,.
\end{equation}
Write~$p,q$ for the projections to the two sides and~$j$ for the diagonal globular section. Each projection is bijective on top cells at a fixed boundary.

Lift the arrow operations unchanged. For the two compositions of~$2$-cells apply the corresponding functor to the two coordinates and to the isomorphisms between them. Lift all remaining operations with~$2$-cell output by~$j$, including the specified adjoints, with one exception. Put
\begin{equation*}
 i_x^D=(i_x,1_{I_x},\phi_x^{-1})\,.
\end{equation*}
For each top operation lift its value along~$p$ uniquely at the prescribed boundary. Once the lower types are fixed, the algebraic axioms are equations of parallel~$3$-cells. They hold by injectivity of~$p$, so~$D$ is a tricategory and~$p$ is strict.

We show that these operations descend along~$q$. In dimensions at most two only the selector changes. Identities and all three compositions of~$3$-cells in~$D$ are componentwise by~\eqref{eq:square}, using cancellation for vertical composition and functoriality for the other two. Consider a structural~$3$-cell~$\Omega:L\tcell R$ with a list of~$2$-cell inputs~$\mathbf z$. Fix all objects and arrows. In~$T$ the boundary expressions~$L,R$ are functors of these inputs. Write~$\boldsymbol\alpha=p\mathbf z$, $\boldsymbol\beta=q\mathbf z$. For a boundary expression~$L$, let~$e_L(\boldsymbol\beta)$ be the isomorphism obtained by replacing each occurrence of a selector constant~$i_x$ by~$1_{I_x}$ using~$\phi_x^{-1}$, leaving the input variables untouched. By induction on~$L$ the isomorphism of the triple~$L^D(\mathbf z)$ is
\begin{equation*}
 \xi_{L^D(\mathbf z)}
   =e_L(\boldsymbol\beta)\dcomp L^T(\boldsymbol\xi)\,.
\end{equation*}
Indeed this is the prescription on variables and constants, and each composition preserves the factorization.

The structural families depending on~$2$-cells are the local associators and unitors, the tensor compositor and the pseudonaturality cells of the structural transformations and their adjoints, together with inverses. Each is natural in these inputs by the corresponding bicategory, pseudofunctor or transformation law. The other structural families, including the adjunction and modification components, have no such inputs. In both cases~\eqref{eq:square} gives
\begin{align*}
 q\Omega^D(\mathbf z)
 &=\xi_{R^D(\mathbf z)}\dcomp\Omega^T(\boldsymbol\alpha)
                         \dcomp\xi_{L^D(\mathbf z)}^{-1}\\
 &=e_R(\boldsymbol\beta)\dcomp\Omega^T(\boldsymbol\beta)
                         \dcomp e_L(\boldsymbol\beta)^{-1}\,.
\end{align*}
Thus the value depends only on the second coordinates. This formula defines the remaining operations of~$T^{\mathrm n}$ and makes~$q$ strict. In particular~$q\phi_x^D=\phi_x^{-1}\dcomp\phi_x$ is an identity. The free inputs of each axiom are subject only to incidence and composability conditions. They lift simultaneously along the globular section~$j$, which need not preserve the selector. Applying~$q$ to the resulting instance in~$D$ proves the axiom in~$T^{\mathrm n}$. The selector compositor is consequently the canonical unitor. Both projections satisfy the cover conditions, and the construction preserves finiteness.
\end{proof}

\subsection{Paths in a Gray-category}

The following use of paths converts comparison up to equivalence into surjectivity at a boundary fixed in advance.

\begin{lem}\label{lem:path}
Let~$p:X\to G$ and~$q:Y\to G$ be strict maps to a Gray-category. Let~$s,t:PG\to G$ be the endpoints of Lack's path object. Form
\begin{equation*}
 R=(X\times Y)\times_{G\times G}PG
 \qquad\text{using }p\times q\text{ and }(s,t)\,.
\end{equation*}
If~$q$ is a triequivalence, $R\to X$ is a strict cover. If~$p$ is a triequivalence, $R\to Y$ is a strict cover. Any pair of globular maps into~$X,Y$ agreeing over~$G$ lifts jointly to~$R$.
\end{lem}
\begin{proof}
We use the description in~\cite[Proposition~4.1]{Lack} and~\cite[Construction~C.1]{Fer}. The endpoints and the constant-path map~$G\to PG$ are Gray-functors, hence strict for the associated algebraic structures. Constant paths give the last assertion.

An object of~$R$ is a triple~$(x,y,a)$ with a biequivalence~$a:px\to qy$. If~$q$ is a triequivalence, essential surjectivity gives such an object over each~$x$. For fixed objects~$(x,y,a),(x',y',b)$ an arrow consists of~$f:x\to x'$, $g:y\to y'$ and an equivalence
\begin{equation*}
 \theta:b\otimes pf\acell qg\otimes a
 \quad\text{in }G(px,qy')\,.
\end{equation*}
The pseudofunctor~$q(-)\otimes a:Y(y,y')\to G(px,qy')$ is a biequivalence. Whiskering by~$a$ has a weak inverse given by whiskering by a weak inverse of~$a$, with the two comparisons obtained from its inverse laws. Hence each~$f$ admits a lift.

Now fix two arrows~$(f,g,\theta)$ and~$(f',g',\theta')$. With~$D=G(px,qy')(b\otimes pf,qg'\otimes a)$, define functors
\begin{align*}
 L:X(x,x')(f,f')&\longrightarrow D\,, & L\alpha&=\theta'\circ(b\otimes p\alpha)\,,\\
 M:Y(y,y')(g,g')&\longrightarrow D\,, & M\beta&=(q\beta\otimes a)\circ\theta\,.
\end{align*}
The second functor is an equivalence since it is induced by the preceding biequivalence followed by composition with~$\theta$. The category of cells at this boundary is the iso-comma category of~$L$ and~$M$. Its objects are triples~$(\alpha,\beta,\Xi)$ with~$\Xi:L\alpha\cong M\beta$. Only~$\Xi$ is required to be invertible. Each~$\alpha$ lifts by essential surjectivity of~$M$. For a morphism to~$(\alpha',\beta',\Xi')$ with given first component~$\Gamma:\alpha\tcell\alpha'$, the second component~$\Delta$ must satisfy
\begin{equation*}
 M\Delta=\Xi'\dcomp L\Gamma\dcomp\Xi^{-1}\,.
\end{equation*}
Full faithfulness gives exactly one such~$\Delta$. This proves the first assertion. If~$p$ is a triequivalence, use essential surjectivity of~$b\otimes p(-)$ and then the equivalence~$L$, solving the same equation for~$L\Gamma$.
\end{proof}

Say that a span~$A\xleftarrow{u}R\xrightarrow{v}B$ of strict covers \emph{realizes} a globular map~$h:\Gl A\to\Gl B$ if some globular section~$s$ of~$u$ satisfies~$vs=h$. We suppress~$\Gl$ on maps when taking their underlying actions. Realizations compose. Indeed, for a second section~$t$ realizing~$k$, the pair~$(s,th)$ takes values in the pullback and realizes~$kh$.

\begin{lem}\label{lem:gray}
Let~$C$ have normal unit selectors and let~$D$ be a Gray-category. The globular map of every triequivalence~$F:C\to D$ has a realization.
\end{lem}
\begin{proof}
Use Garner's replacement~$\epsilon:QC\to C$ and the strict map~$\overline F:QC\to D$ corresponding to the unbiased homomorphism associated to~$F$~\cite[Propositions~3.4 and~3.9, Definition~3.10 and Proposition~4.4]{Gar}. Both endpoints have normal unit selectors, as required in~\cite[\S3.1, footnote~1]{Gar}. No normality of the local pseudofunctors of~$F$ is needed. The naturality cell for the comparison of unit selectors at the sole identity is determined by the transformation unit law.

Here~$QC$ has the same objects as~$C$ and formal unit and binary composition expressions on its arrows. Write~$\term u$ for evaluation. For parallel expressions~$u,v$ it has a generator~$[\alpha]_{u,v}$ for every~$\alpha:\term u\acell\term v$. At any fixed pair of parallel~$2$-cells evaluation is bijective on~$3$-cells. Thus~$\epsilon$ is a strict cover. Taking single generators in dimensions~$1,2$ and the unique lifts between them in dimension~$3$ gives a globular section~$j$.

At fixed~$u,v$ the inclusion by generators
\begin{equation*}
 C(x,y)(\term u,\term v)\longrightarrow QC(x,y)(u,v)
\end{equation*}
is fully faithful, and every~$2$-cell is isomorphic to the generator with its evaluation by lifting an identity. On this subcategory~$\overline F$ acts by
\begin{equation}\label{eq:kappa}
 \alpha\longmapsto \kappa_v^\bullet\circ(F\alpha\circ\kappa_u)\,,
 \qquad \kappa_u:\overline F u\acell F\term u\,,
\end{equation}
with the same whiskering on~$3$-cells. The~$\kappa$'s are equivalences built from the comparison data of~$F$. Thus~\eqref{eq:kappa} is an equivalence of categories. It follows that~$\overline F$ is locally an equivalence on these hom-categories. It agrees with~$F$ on objects and generating arrows, giving both remaining essential surjectivities.

For a generator~$[f]$, both~$\kappa_{[f]}$ and its reverse are identities~\cite[proof of Proposition~4.4]{Gar}. The hom-bicategories of~$D$ are strict~$2$-categories. Thus~$\overline F j=F$ on all four dimensions, including the action on~$3$-cells. Apply Lemma~\ref{lem:path} to~$\overline F$ and~$\id_D$. The pair~$(j,F)$ lifts by constant paths. Composing the projection to~$QC$ with~$\epsilon$ gives the asserted realization.
\end{proof}

\subsection{Retaining the action on cells}

It remains to pass from an arbitrary tricategory to a Gray-category without collapsing distinct cells that we may wish to prescribe. We use a product to separate their images.

\begin{lem}\label{lem:labels}
For every algebraic tricategory~$T$ there exist a Gray-category~$G$ and triequivalences~$j:T\to G$, $k:G\to T$ whose globular maps admit realizations and satisfy~$\Gl k\,\Gl j=\id_{\Gl T}$.
\end{lem}
\begin{proof}
First obtain a span of strict covers~$T\xleftarrow{u}X\xrightarrow{v}G_0$ with~$G_0$ Gray. If~$T$ has normal unit selectors, the coherence theorem~\cite[Corollary~8.2.1]{Gur} supplies a triequivalence~$T\to G_0$. The Gray-category in that proof can be taken small. Its objects are indexed by those of~$T$, and the transformations, modifications and perturbations between the small-valued representables are specified by sets of components. Lemma~\ref{lem:gray} now gives the span. For arbitrary selectors apply this argument to~$T^{\mathrm n}$ and compose with Lemma~\ref{lem:normalize} by pullback. In the normal convention the entire construction stays within that convention.

For the separation step take a nonempty set~$E$ containing a copy of~$T_0$ and commutative monoids~$M,N$ containing copies as sets of~$T_1,T_2$, respectively. Free commutative monoids suffice. Define a strict~$3$-category~$D$ with objects~$E$, arrows labelled by~$M$ at every pair of objects, and~$2$-cells labelled by~$N$ at every parallel pair of arrows. There is one~$3$-cell at each boundary. Compose arrows by addition in~$M$ and use addition in~$N$ for both compositions of~$2$-cells. Units have label zero. Commutativity in~$N$ gives interchange, and all equations in dimension three hold by uniqueness. Thus~$D\to\mathbf 1$ is a strict cover.

Set~$G=G_0\times D$. Both legs of
\begin{equation*}
 T\xleftarrow{\,u'=u\mathrm{pr}_X\,}X\times D
       \xrightarrow{\,v'=v\times\id_D\,}G
\end{equation*}
are strict covers. Choose a globular section~$s$ of~$u'$ using the chosen distinct labels in dimensions~$0,1,2$. Then~$j=v's$ is injective through dimension two. If two~$3$-cells have the same image, their boundaries coincide by this injectivity, and faithfulness of~$v'$ at that boundary gives equality after~$s$, hence equality in~$T$.

On the subglobular set~$j(\Gl T)$ prescribe a section of~$v'$ by~$rj=s$. Injectivity makes this well defined. Extend~$r$ by Lemma~\ref{lem:section} and put~$k=u'r$. The same lemma makes both~$s$ and~$r$ triequivalences. The displayed span and its reversal realize~$j$ and~$k$, and~$kj=u's$ on cells.
\end{proof}

\begin{prop}[Realization of a triequivalence]\label{prop:strict}
For any triequivalence~$F:A\to B$ there are strict covers~$A\xleftarrow{p}R\xrightarrow{q}B$ and a globular map~$s:\Gl A\to\Gl R$ such that
\begin{equation}\label{eq:real}
 ps=\id_{\Gl A}\,,\qquad qs=\Gl F\,.
\end{equation}
Conversely, any common strict cover gives a triequivalence~$A\to B$.
\end{prop}
\begin{proof}
In the algebraic presentation use Lemma~\ref{lem:labels} at both endpoints. The triequivalence~$j_B F k_A$ is between Gray-categories, so Lemma~\ref{lem:gray} applies. Compose the realizations of~$j_A$, $j_B F k_A$ and~$k_B$ by pullback. Their composite acts on cells as~$F$ since~$k_Aj_A$ and~$k_Bj_B$ act as identities. Conversely compose a section from Lemma~\ref{lem:section} with the second leg.

For GPS data expand~$A,B,F$ as in Section~\ref{sec:present}, apply the algebraic result and forget the auxiliary adjoints. For the converse in this presentation one can lift a globular section directly. Lift the two comparison components of the identity and all their weak inverse witnesses, followed by the top data as in Lemma~\ref{lem:section}. The resulting comparisons are componentwise equivalences and satisfy the same equations. This argument needs no compatibility of independently chosen adjoints on the two ends of a cover.
\end{proof}

The equalities in~\eqref{eq:real} are equalities of globular maps. The comparison cells of the given~$F$ need not be the ones obtained from a weak section of~$p$.

\section{Dependent sorts for formal boundaries}\label{sec:syntax}

A literal equation~$g\otimes f=h$ is too rigid for a test of triequivalence. We first describe the boundaries at which one can ask for a cell, and then specify which equations survive passage along a cover.

\subsection{Spans and contexts}

A vocabulary for first-order logic with dependent sorts (FOLDS) is a skeletal category with only identity endomorphisms and finitely many arrows out of each object. Some objects receiving no nonidentity arrow are designated as relations. The others are \emph{kinds}~\cite[\S1]{Mak}. A diagram~$M$ on the kinds takes values in~$\Set$. For each symbol~$K$, let~$M[K]$ be the set of compatible boundaries
\begin{equation*}
 (m_u)_{u:K\to J,\ u\ne 1}\,,\qquad m_u\in M(J)\,,\qquad M(v)m_u=m_{vu}\,.
\end{equation*}
A structure also specifies a subset~$M(D)\subseteq M[D]$ for every relation~$D$. A kind has a boundary map~$M(K)\to M[K]$. We use FOLDS without built-in equality.

A context~$\Delta$ is a finite ordered list of slots. Each has a kind and a compatible list of earlier slots as its faces. Write~$M[\Delta]$ for its assignments. To adjoin a kind~$K$ over~$\Delta$, give it one outgoing nonidentity arrow per slot, with codomain the kind of that slot. Composition with a face gives the arrow indexed by the designated earlier slot. Compatibility makes this associative, and~$M[K]=M[\Delta]$. Different slots remain different arrows even if their kinds and faces coincide. A relation is adjoined in the same way and is never used as a face. Substitution of slots respects kinds and faces and can use one slot more than once.

\begin{defi}\label{def:span}
An~$L$-\emph{equivalence} of~$M,N$ is a span of kind diagrams~$M\xleftarrow{p}W\xrightarrow{q}N$ satisfying the following two conditions~\cite[\S5, pp.~42--43]{Mak}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Both legs are \emph{very surjective}. For each kind~$K$ the two maps
\begin{equation*}
 W(K)\longrightarrow W[K]\times_{M[K]}M(K)\,,\qquad
 W(K)\longrightarrow W[K]\times_{N[K]}N(K)
\end{equation*}
are surjective.
\item For every relation~$D$ and every~$w\in W[D]$,
\begin{equation}\label{eq:match}
 pw\in M(D)\quad\Longleftrightarrow\quad qw\in N(D)\,.
\end{equation}
\end{enumerate}
We write~$(M,a)\sim_L(N,b)$ if the span can be chosen with an assignment~$w\in W[\Delta]$ over~$a,b$. For the empty context write~$M\sim_L N$.
\end{defi}

Matching assignments satisfy the same FOLDS formulas. For atoms use~\eqref{eq:match}. Boolean connectives preserve agreement, and a witness for an existential quantifier lifts over the given assignment along one leg and projects along the other. Notice that the apex needs no operations. This is precisely why the choice of boundary slots matters.

\subsection{Cell terms}

Start with four globular kinds~$\Of,\Af,\Cf,\Df$, for objects, arrows,~$2$-cells and~$3$-cells. The two endpoints in each positive dimension are independent slots with their common lower boundary. The \emph{globular contexts} use only these kinds. An assignment in a tricategory~$T$ amounts to a globular map~$X\to\Gl T$ from the finite globular set of slots. In particular a loop may be assigned to an arrow with two distinct endpoint slots.

More kinds can be formed using typed expressions. We grade kinds by cell dimension. A~$1$-term is an arrow slot, a unit, or a parenthesized composite of such terms. A~$2$-term uses~$2$-slots, identities, the two compositions and structural~$2$-cells, with their actual formal sources and targets. A~$3$-term likewise uses~$3$-slots, compositions, identities and structural cells, including the specified inverses of invertible structural~$3$-cells. In the normal convention eliminate the abbreviations for the unit selector before forming terms. In the algebraic language the specified adjoints and adjunction cells are also available.

Over a context~$\Delta$ in dimensions less than~$k$, where~$k=2,3$, and for formally parallel~$(k-1)$-terms~$b,c$, adjoin a kind with fibre at~$z$ given by
\begin{equation}\label{eq:fibre}
 T_k(\term b_z,\term c_z)=
 \{\,\xi\mid \xi\text{ is a }k\text{-cell of }T
          \text{ from }\term b_z\text{ to }\term c_z\,\}\,.
\end{equation}
Here~$\term b_z$ is evaluation at~$z$. An element consists of~$z$ and the cell~$\xi$. A slot of this kind can in turn be used as a cell term with endpoints obtained by the indicated substitution of its faces. Over a context through dimension three, a pair of formally parallel~$3$-terms~$P,Q$ gives a relation
\begin{equation}\label{eq:test}
 [P=Q]_\Delta(z)\quad\Longleftrightarrow\quad \term P_z=\term Q_z\,.
\end{equation}
Only the projections to slots occur as face maps. Operations inside~$b,c,P,Q$ index the symbols of the vocabulary.

Allow all such finite lists and terms, with countably many tagged copies of each higher kind and test, and just one object and one arrow kind. We obtain a countable vocabulary~$\bigL$ with interpretation~$S(T)$. Every proper arrow lowers the grade if relations are given grade four. The intrinsic level of a symbol in the sense of~\cite[\S1]{Mak} can be smaller. The finite vocabulary below uses only the direct data. When we use all terms in Section~\ref{sec:all} we take the algebraic language.

\begin{lem}\label{lem:fo}
The interpretation~$S$ is first-order definable symbol by symbol and functorial for strict maps. A strict cover induces a very surjective map on kinds which preserves and reflects every relation. The same holds on any full sub-vocabulary closed under faces.
\end{lem}
\begin{proof}
Each element is coded by finitely many labels and a cell with two specified endpoints. Evaluating a fixed term is first-order definable, using graphs for partial operations. These descriptions commute with strict maps. At a given lifted assignment, strictness identifies the projections of both endpoints in~\eqref{eq:fibre} with the required endpoints downstairs. The cover property therefore gives all lifts. In~\eqref{eq:test} the two terms already have the same boundary upstairs, so injectivity on that hom-set reflects equality. Restriction retaining all faces does not change any of these fibres.
\end{proof}

\begin{ex}\label{ex:false}
Take the strict~$2$-category with one object whose hom is the indiscrete groupoid on~$I,J$ with strict tensor given by unit~$I$ and~$J\otimes J=J$. Adjoin only identity~$3$-cells. The projection to the terminal tricategory is a strict cover. At~$g=f=I$, $h=J$, the equality~$g\otimes f=h$ fails and becomes true after projection. The fibre of~$2$-cells from~$g\otimes f$ to~$h$, however, is a singleton on both sides. Its unique element is an equivalence. Thus one can ask for a comparison between the two arrows without requiring them to coincide.
\end{ex}

\section{A finite vocabulary}\label{sec:finite}

The bound on the vocabulary comes from the definition of a single trihomomorphism. Its components determine kinds and its laws determine relations. We describe the components first, while the source and target are both visible. Then we remove the source operations from the vocabulary.

\subsection{Components and their boundaries}

Fix the definition in~\cite[Definition~3.3.1, pp.~29--32]{Gur}. Let~$H:C\to T$ be a prospective trihomomorphism. We write~$[u]$ for the literal action of~$H$ on a source cell or expression~$u$ in any of the four dimensions. In particular~$[\beta\circ\alpha]$ denotes a single value of~$H$. We suppress the name of~$T$ on target operations.

The four globular actions are supplemented by the comparison components
\begin{equation}\label{eq:chi}
 \chi_{g,f}:[g]\otimes[f]\acell[g\otimes f]\,,\qquad
 \iota_x:I_{[x]}\acell[I_x]\,.
\end{equation}
For each of the two families~$d:u\acell v$ in~\eqref{eq:chi} use a reverse family~$\bar d:v\acell u$ and invertible witnesses
\begin{equation}\label{eq:quasi}
 A_d:\bar d\circ d\tcell 1_u\,,\qquad B_d:d\circ\bar d\tcell 1_v\,.
\end{equation}
These are componentwise witnesses only. Once pseudonaturality of~$d$ holds, the criterion in Section~\ref{sec:present} supplies a pseudonatural adjoint equivalence. Its auxiliary choices may differ from~\eqref{eq:quasi}. No prescribed choice of an adjoint enters the interpretation.

There are seven more invertible~$3$-cell families. The two local pseudofunctor constraints are
\begin{equation}\label{eq:local}
 U_f:1_{[f]}\tcell[1_f]\,,\qquad
 V_{\beta,\alpha}:[\beta]\circ[\alpha]\tcell[\beta\circ\alpha]\,.
\end{equation}
For~$\alpha:f\acell f'$ and~$\beta:g\acell g'$ in consecutive hom-bicategories, the pseudonaturality cells for composition and units have types
\begin{align}
 \nat^\chi_{\beta,\alpha} &: \chi_{g',f'}\circ([\beta]\otimes[\alpha])
       \tcell [\beta\otimes\alpha]\circ\chi_{g,f}\,,\label{eq:nchi}\\
 \nat^\iota_x &: \iota_x\circ i_{[x]}\tcell [i_x]\circ\iota_x\,.\label{eq:niota}
\end{align}
In particular,~$[i_x]$ specializes to~$[1_{I_x}]$ in the normal convention. It still has its own slot. For example, the target of the unit comparison transformation is the composite pseudofunctor~$HI_x$. Its two constraints are
\begin{equation*}
 U^{HI_x}=[\phi_x]\dcomp U_{I_x}\,,\qquad
 V^{HI_x}=[V^{I_x}]\dcomp V_{i_x,i_x}\,.
\end{equation*}
Here~$V^{I_x}:i_x\circ i_x\tcell i_x$ is the selector compositor. The two ends of its bracketed image require the slots~$[i_x\circ i_x]$ and~$[i_x]$, even though the domain of the selector has a single arrow.

The remaining families are the components of the three modifications. For~$f:x\to y$ the unit components have types
\begin{align}
 \gamma_f &: [\ell_f]\circ\bigl(\chi_{I_y,f}\circ(\iota_y\otimes 1_{[f]})\bigr)
           \tcell \ell_{[f]}\,,\label{eq:left}\\
 \delta_f &: [r^+_f]\tcell
       \chi_{f,I_x}\circ\bigl((1_{[f]}\otimes\iota_x)\circ r^+_{[f]}\bigr)\,.\label{eq:right}
\end{align}
The associativity component~$\omega_{h,g,f}:b\tcell c$ has boundaries
\begin{equation}\label{eq:omega}
\begin{aligned}
 b&=[a_{h,g,f}]\circ
       \bigl(\chi_{h\otimes g,f}\circ(\chi_{h,g}\otimes 1_{[f]})\bigr)\,,\\
 c&=\chi_{h,g\otimes f}\circ
       \bigl((1_{[h]}\otimes\chi_{g,f})\circ a_{[h],[g],[f]}\bigr)\,.
\end{aligned}
\end{equation}
Both go from~$([h]\otimes[g])\otimes[f]$ to~$[h\otimes(g\otimes f)]$. We use the displayed associations throughout, conjugating a component by local associators and unitors if its defining pasting uses another association. We choose the direction of an invertible component as displayed and use its inverse for the reverse direction.

Each of the eleven invertible families, including the four in~\eqref{eq:quasi}, receives a separate reverse~$3$-cell family and both inverse equations. Thus every component ranges over the whole fibre of its type. Invertibility will be enforced by equations.

\subsection{The equations}

For clarity, the following table counts schemes. A variable in a product of hom-bicategories denotes one tuple, so naturality in this product is one scheme. The two transformations are treated separately even when the domain of one is terminal.

\begin{center}
\begin{tabular}{@{}l l r@{}}
\toprule
Data & Equations & Number\\
\midrule
Action on~$3$-cells & Identity and composition & 2\\
$U,V$ & Naturality of~$V$, associativity, two units & 4\\
$\nat^\chi,\nat^\iota$ & Naturality, identity and composition for each & 6\\
$\omega,\gamma,\delta$ & One modification law for each & 3\\
Coherence & The pastings for~$\pi$ and~$\mu$ & 2\\
Reverse~$3$-cells & Two inverse laws for each of eleven pairs & 22\\
\midrule
 & Total & 39\\
\bottomrule
\end{tabular}
\end{center}

The first row reads
\begin{equation}\label{eq:fun}
 [1_\alpha]=1_{[\alpha]}\,,\qquad
 [\Delta\dcomp\Gamma]=[\Delta]\dcomp[\Gamma]\,.
\end{equation}
For example, if~$\Gamma:\alpha\tcell\alpha'$ and~$\Delta:\beta\tcell\beta'$ are composable along an arrow, naturality in the second row reads
\begin{equation}\label{eq:natV}
 V_{\beta',\alpha'}\dcomp([\Delta]\circ[\Gamma])
     =[\Delta\circ\Gamma]\dcomp V_{\beta,\alpha}\,.
\end{equation}
For the three other equations in that row, compare the two ways of applying~$V$ to a triple, with the local associators, and the ways of removing a left or a right identity using~$U,V$ and the corresponding local unitor. In particular the left unit law, with local left unitor~$l$, is
\begin{equation*}
 [l_\alpha]\dcomp V_{1_g,\alpha}\dcomp(U_g\circ 1_{[\alpha]})=l_{[\alpha]}
 \qquad(\alpha:f\acell g)\,.
\end{equation*}

Here are explicit conventions for the next two rows. In a hom-bicategory, for pseudofunctors~$P,Q$ and a transformation~$d:P\Rightarrow Q$, write~$n_u:d_y\circ Pu\tcell Qu\circ d_x$ for~$u:x\to y$. For~$\xi:u\Rightarrow u'$ the naturality equation is
\begin{equation*}
 (Q\xi\circ 1_{d_x})\dcomp n_u=n_{u'}\dcomp(1_{d_y}\circ P\xi)\,.
\end{equation*}
For the identity compare~$n_{1_x}$ with the path from~$d_x\circ P1_x$ to~$Q1_x\circ d_x$ that first removes~$P1_x$ by the inverse unit constraint of~$P$, applies the local right unitor and inverse left unitor, and inserts~$Q1_x$ by the unit constraint of~$Q$. For~$u:x\to y$ and~$v:y\to z$, compare~$n_{vu}$ with the path
\begin{equation*}
 d_z\circ P(vu)\longrightarrow d_z\circ(Pv\circ Pu)
 \longrightarrow (Qv\circ Qu)\circ d_x
 \longrightarrow Q(vu)\circ d_x\,.
\end{equation*}
Use the inverse compositor of~$P$, then~$n_v,n_u$ in order, then the compositor of~$Q$, with the requisite local associators. Apply the three equations to the two transformations in~\eqref{eq:nchi}--\eqref{eq:niota}. For a modification~$m:d\Rrightarrow e$ use the single equation
\begin{equation*}
 (1_{Qu}\circ m_x)\dcomp n^d_u=n^e_u\dcomp(m_y\circ 1_{Pu})\,.
\end{equation*}
For each of~\eqref{eq:left}--\eqref{eq:omega}, $d,e$ are the indicated composites of transformations. For their naturality cells, precomposition substitutes the input and vertical composition pastes the two squares. Postcomposition by a pseudofunctor~$R$ uses the path
\begin{equation*}
 R d_y\circ RPu\xrightarrow{V^R}R(d_y\circ Pu)
   \xrightarrow{R(n^d_u)}R(Qu\circ d_x)
   \xrightarrow{(V^R)^{-1}} RQu\circ R d_x\,.
\end{equation*}

\paragraph{The two coherence pastings.}
We spell out the indexing of the fifth row, since it is here that the image of a source constraint and the constraint of the target must remain distinct. Use the two diagrams of~\cite[Definition~3.3.1, pp.~31--32]{Gur}, with the conventions of~\cite[Remark~3.1.6]{Gur}. They can be read as follows. For a parenthesized expression~$t$ on arrows and units, let~$t'$ denote the same expression on their images, with target units. Write~$c_t:t'\acell[t]$ for the comparison obtained recursively by
\begin{equation*}
 c_f=1_{[f]}\,,\qquad c_{I_x}=\iota_x\,,\qquad
 c_{u\otimes v}=\chi_{u,v}\circ(c_u\otimes c_v)\,.
\end{equation*}
Here an input leaf and a formal unit are different expressions, even when the leaf is assigned a unit.

An elementary reassociation or unit step~$e:t\acell s$ has a comparison square
\begin{equation}\label{eq:theta}
 \Theta_e:[e]\circ c_t\tcell c_s\circ e'\,.
\end{equation}
At the root use~$\omega,\gamma$ or~$\delta$ for the evaluated subexpressions, whiskered by their comparisons. Move those comparisons through the target constraint by pseudonaturality. For instance, for~$a_{u,v,w}$ the output of the whiskered~$\omega$ contains
\begin{equation*}
 a_{[u],[v],[w]}\circ\bigl((c_u\otimes c_v)\otimes c_w\bigr)\,.
\end{equation*}
Its naturality cell changes this to~$\bigl(c_u\otimes(c_v\otimes c_w)\bigr)\circ a_{u',v',w'}$. Here and in the unit steps expand composites of tensors by their tensor constraints. Replace a tensor of identities by the identity using the inverse tensor unit constraint. For a unit selector use~$\phi_x$ or its inverse to pass between~$1_{I_x}$ and~$i_x$.

For a step inside a larger tensor, first move its image past the outer~$\chi$ by inverse pseudonaturality~\eqref{eq:nchi}, using the inverse~$U$ on an unchanged factor. Use the tensor compositor to separate the two factors, apply the inner square, and reassemble with the tensor compositor. For example, for~$e:u\acell s$ in the left factor the successive boundaries are
\begin{align*}
 [e\otimes 1_v]\circ c_{u\otimes v}
 &\longrightarrow \chi_{s,v}\circ\bigl(([e]\circ c_u)\otimes c_v\bigr)\\
 &\longrightarrow \chi_{s,v}\circ\bigl((c_s\circ e')\otimes c_v\bigr)\\
 &\longrightarrow c_{s\otimes v}\circ(e'\otimes 1_{v'})\,.
\end{align*}
The middle map uses~$\Theta_e$. The first removes~$1_{[v]}\circ c_v$ by the local left unitor, and the last inserts~$c_v\circ 1_{v'}$ by the inverse right unitor. This gives~\eqref{eq:theta} by induction on the position of the step. For a path~$P$ of steps, expand its image by inverse local compositors~$V$, then paste the successive squares to get~$\Theta_P$. For the empty path use inverse~$U$ and the local unitors.

For~$\Omega:P\tcell Q$ the equation of the two pastings is
\begin{equation}\label{eq:outer}
 (1_{c_s}\circ\Omega')\dcomp\Theta_P
      =\Theta_Q\dcomp([\Omega]\circ 1_{c_t})\,.
\end{equation}
For~$\pi$, take~$t=((k\otimes h)\otimes g)\otimes f$ and~$s=k\otimes(h\otimes(g\otimes f))$. The long path reassociates first the left triple, then at the root, then the right triple. The short path reassociates twice at the root. Take~$P$ to be the long path and~$Q$ the short one. For~$\mu$ the path from~$g\otimes f$ back to itself is
\begin{equation*}
 g\otimes f \xRightarrow{\,r^+_g\otimes 1_f\,}
 (g\otimes I_y)\otimes f \xRightarrow{\,a_{g,I_y,f}\,}
 g\otimes(I_y\otimes f) \xRightarrow{\,1_g\otimes\ell_f\,} g\otimes f\,,
\end{equation*}
and we take this path as~$P$, with~$Q$ empty. Thus~$\pi$ and~$\mu$ are oriented from~$P$ to~$Q$. If a structural modification is given in the opposite direction, use its inverse at both endpoints, taking the inverse in the source before applying brackets. These are the two homomorphism axioms. The modifications~$\lambda,\rho$ belong to the endpoint tricategories. They do not index additional homomorphism axioms in this definition.

Fix a fully typed expansion of each pasting before replacing components by slots. Insert local constraints and expand conjugated images into literal images and comparisons~\cite[pp.~3--4]{GG}. An inverse comparison uses its reverse slot. A source inverse stays inside the brackets, as in~$[\Xi^{-1}]$, since an unrestricted~$[\Xi]$ has no inverse operation. Coherence for bicategories and pseudofunctors justifies the suppressed constraints for actual homomorphisms~\cite[Remark~3.1.6]{Gur}. Different expansions need not define the same predicate on arbitrary slot assignments.

\subsection{From components to slots}\label{sec:recipe}

Use a separate kind for each component family, including each reverse. We now specify its faces. The distinction between a source expression and a target expression is essential. In~\eqref{eq:chi}, $[g\otimes f]$ is an arrow slot~$h$ with the indicated endpoints. The target expression~$[g]\otimes[f]$ is a composite of two slots. Thus the kind for~$\chi$ is indexed by a triangle of arrows~$f_0,g_0,h$, and its fibre is the set of \emph{all} cells~$g_0\otimes f_0\acell h$. The reverse kind has the same faces and reversed endpoints. The two kinds for~$\iota$ use one object and a loop.

More precisely, name an occurrence by its family and its ordered list of source arguments, with the endpoints supplied by the declared source types. Use the four globular kinds for brackets. Form the boundary context for a family by the following rule.

\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item In its two endpoint terms replace each occurrence of a component by a slot of its kind. Stop at the component. Its source arguments are indices, so none of their internal operations is performed in the target.
\item Add all faces of these slots. If a face of the generic occurrence~$d(\mathbf x)$ is~$c(\mathbf u(\mathbf x))$, its value at~$d(\mathbf t)$ is the slot~$c(\mathbf u(\mathbf t))$. Identify occurrences of the same family with the same formal list of arguments. Order the slots by dimension and then by first occurrence.
\item Adjoin the kind over this list using~\eqref{eq:fibre}. A reverse~$3$-cell has the same list with the two terms interchanged. For each equation use the joint list from its two sides, now including the top occurrences, and adjoin~\eqref{eq:test}.
\end{enumerate}

This rule uses only syntactic substitution. Compute the faces of source expressions by their typing rules, eliminating the normal selector abbreviations if applicable. In the domain~$\mathbf 1$ of the selectors, reduce every input to the sole cell of the appropriate dimension before indexing~$\nat^\iota$. This does not equate~$i_x\circ i_x$ with~$i_x$ in a hom-bicategory. The dependencies of a component have strictly smaller dimension. Below dimension three the biased structure has no equations between cell terms other than typing and the indicated abbreviations. In particular~$1_{g\otimes f}$ and~$1_g\otimes 1_f$ are related by a constraint. They are not identified in a list. All top slots of the same law have faces in the joint lower list. Iterated face substitution agrees with direct substitution by associativity of substitution of terms. This proves that the lists are contexts and that the resulting endpoint terms are formally parallel. The top equations of the source are never needed to identify faces.

For instance the two~$2$-slot faces of~$[\Delta\circ\Gamma]$ in~\eqref{eq:natV} are~$[\beta\circ\alpha]$ and~$[\beta'\circ\alpha']$. They are also the respective output slots in the boundaries of the two~$V$'s. In~\eqref{eq:omega} the output arrow slot of~$\chi_{h\otimes g,f}$ is the source arrow slot of~$[a_{h,g,f}]$. In~\eqref{eq:outer} the slot~$[\Omega]$ and the structural term~$\Omega'$ play different roles even for the identity homomorphism.

If a substitution makes two formal argument lists coincide, it sends their slots to the same slot in the new list. If two lists merely \emph{evaluate} to the same tuple, an assignment may use the same element for both. Neither event changes the generic kind. In particular, in the composition test of~\eqref{eq:fun} the slots for the two factors and the result are distinct. Their assignments will be allowed to vary independently subject to their faces.

\begin{prop}\label{prop:remove}
The resulting vocabulary~$\smallL$ uses at most~$30$ kinds and~$39$ relations. The kinds are unrestricted cell fibres and the relations are equations of formally parallel~$3$-terms. Its interpretation~$\sat T$ is first-order definable from the direct GPS data.
\end{prop}
\begin{proof}
The four globular kinds and the four comparison and reverse kinds of dimension two are followed by eleven pairs of top kinds. This gives~$4+4+2(7+4)=30$. Each row of the table contributes one relation per equation scheme, giving~$2+4+6+3+2+22=39$. Each scheme is finite, and the recursive construction includes every face of every retained symbol. Give copies distinct tags even if their shapes coincide. Hence~$\sat T$ is the restriction of~$S(T)$ to a finite full sub-vocabulary closed under faces, and Lemma~\ref{lem:fo} applies. The symbols for the reverses in~\eqref{eq:quasi} are variable slots, so this interpretation makes no choice of adjoints in~$T$.
\end{proof}

\section{Realizing a logical span}\label{sec:detect}

Suppose given an~$\smallL$-equivalence
\begin{equation}\label{eq:W}
 \sat A\xleftarrow{p} W\xrightarrow{q}\sat B\,.
\end{equation}
We first transfer homomorphism data from~$A$ to~$B$. To realize all matching parameters at once, we will apply the transfer to a cover of~$A$ built from the globular part of~$W$.

\subsection{Transfer with prescribed lifts}

\begin{lem}\label{lem:transfer}
Let~$H:C\to A$ be a trihomomorphism. Suppose a globular map~$s:\Gl C\to W_{\mathrm{gl}}$ into the four globular kinds satisfies~$ps=\Gl H$. There is a trihomomorphism~$K:C\to B$ with~$\Gl K=qs$.
\end{lem}
\begin{proof}
Take the direct components of~$H$ and equip its comparison components with the witnesses in~\eqref{eq:quasi}. For each family~$d$ and each actual source tuple~$\mathbf t$ choose one element~$w_d(\mathbf t)$ of its kind in~$W$. Use~$s$ on the four globular families. For the others proceed by dimension. At a face indexed by~$c(\mathbf u)$ prescribe~$w_c(\mathbf u(\mathbf t))$. The prescriptions agree along every face chain because evaluation of source terms commutes with substitution. Their~$p$-images are exactly the labels of the element represented by~$H_d(\mathbf t)$. Lift this element by very surjectivity of~$p$. All choices are indexed by sets. Write~$K_d(\mathbf t)$ for the cell coordinate of~$q w_d(\mathbf t)$.

For a law at~$\mathbf z$ the selected elements give a single assignment~$\widehat{\mathbf z}$ to its joint list. Indeed a repeated occurrence of the same family at the same tuple uses the same selection, including when two source terms happen to have equal values in~$C$. For either side~$P$ of the law write~$P^\flat$ for the target term after replacement. Induction on that term gives
\begin{equation}\label{eq:eval}
 \term{P^\flat}_{p\widehat{\mathbf z}}=P(H,\mathbf z)\,,
 \qquad
 \term{P^\flat}_{q\widehat{\mathbf z}}=P(K,\mathbf z)\,.
\end{equation}
For a slot these equalities are the definitions of its two projections. At each operation the inductive equalities identify its arguments and their boundaries, so applying the operation at that endpoint proves the next step. Nothing is composed in~$W$.

By~\eqref{eq:eval} the relation for the law holds at the~$p$-image. It holds at the~$q$-image by~\eqref{eq:match}. This proves all equations for~$K$, including the inverse equations. In particular~\eqref{eq:quasi} makes its comparisons componentwise equivalences. The criterion of Section~\ref{sec:present} supplies any required adjoint data, retaining the forward components and all four globular actions.
\end{proof}

\subsection{Equality from composition}

The tests for~\eqref{eq:fun} have a second use. Denote their two relation symbols by~$J$ and~$M$, with the lower faces understood. Then~$J(i)$ says that~$i$ is an identity, and~$M(i,u,v)$ says that~$v=i\dcomp u$. In particular the following is an equality-free formula for equality of parallel top cells~$u,v:\alpha\tcell\beta$ in any~$\sat T$.
\begin{equation}\label{eq:equal}
 \exists i:\Df(\beta,\beta)\ \bigl(J(i)\wedge M(i,u,v)\bigr)\,.
\end{equation}
The notation~$\Df(\beta,\beta)$ includes the faces of~$\beta$. Repeating~$\beta$ in the two endpoint positions is an allowed substitution.

\begin{lem}\label{lem:two}
For each fixed parallel pair~$b,c$ of globular~$2$-cells in~$W$, the image
\begin{equation}\label{eq:graph}
 D_W(b,c)=\{\,(pu,qu)\mid u:b\tcell c\text{ in }W_{\mathrm{gl}}\,\}
 \subseteq A_3(pb,pc)\times B_3(qb,qc)
\end{equation}
is the graph of a bijection.
\end{lem}
\begin{proof}
The projections are onto by very surjectivity. Formula~\eqref{eq:equal} has the same truth value on any matching pair of assignments. Hence~$pu=pv$ if and only if~$qu=qv$ for all~$u,v$ at this boundary. This is injectivity of both projections of the image.
\end{proof}

\begin{ex}[Equivalences inside the finite language]\label{ex:positive}
The same relations give a positive existential test for invertibility of a globular~$3$-cell. Quantify over a reverse and two identities, require~$J$ of the identities and use~$M$ for the two composites. For a comparison~$3$-slot, quantify over its reverse kind and use its two inverse equations.

For~$\alpha:f\acell g$, quantify over~$\beta:g\acell f$ and~$h:f\acell f$. Ask for invertible slots of the shapes
\begin{equation*}
 1_f\tcell h\quad (U)\,,\qquad \beta\circ\alpha\tcell h\quad (V)\,.
\end{equation*}
Require the analogous pair at~$g$ with~$\alpha\circ\beta$. These conditions are equivalent to~$\alpha$ being an equivalence. Indeed one may take~$h=1_f$ in the forward direction, and in the converse direction the two isomorphisms with common target supply the inverse law.

For~$f:x\to y$ quantify over~$g:y\to x$ and~$h:x\to x$, and ask for slots~$I_x\acell h$ and~$g\otimes f\acell h$ of the~$\iota$ and~$\chi$ kinds, equipped with the witnesses of~\eqref{eq:quasi} and their inverse equations. Repeat at~$y$. These tests express biequivalence by transitivity and symmetry of equivalence in each hom-bicategory. All three descriptions use only existential quantification and conjunction of the named relations.
\end{ex}

\subsection{A tricategory on the globular part}

\begin{prop}\label{prop:detect}
In~\eqref{eq:W} keep the globular cells of~$W$ through dimension two and replace each top fibre by~$D_W(b,c)$. The resulting globular set underlies a tricategory~$R$ with a strict cover~$P:R\to A$ and a triequivalence~$Q:R\to B$ acting by the two projections. In particular every globular assignment in~$W$ descends to one in~$R$ with both images unchanged.
\end{prop}
\begin{proof}
Take the disjoint union of the sets~$D_W(b,c)$ over their boundaries, so coinciding pairs at different boundaries remain distinct. The projections on this globular set are surjective at every prescribed boundary through dimension two, and both are bijections on the top fibres by Lemma~\ref{lem:two}. We construct the structure of~$R$ over~$A$.

In the algebraic presentation, first lift the unit arrows and binary composites of arrows along~$P$ for all inputs. Next lift the operations with~$2$-cell output at the boundaries already determined. These include local identities and composition, tensor, the selector cells, the associator and unit comparisons and their specified reverses. In the normal convention use the identity for the selector cell. Every boundary projects to the required boundary by the preceding choices.

For every operation or constraint with~$3$-cell output use the unique lift of its value in~$A$. This includes the structural inverses and all adjunction data. To verify that this defines a tricategory, observe that the local category laws, the bicategory and pseudofunctor laws, the transformation and modification laws, the adjunction triangles and the three outer tricategory axioms are all equations between parallel~$3$-cells once the boundary prescriptions have been made~\cite[Definition~3.1.2]{Gur}. Their images under~$P$ hold, so injectivity proves them in~$R$. In the GPS case first expand~$A$ and perform the same construction, then forget the auxiliary structure on~$R$. In either case~$P$ is a strict cover.

Regard~$P$ as a trihomomorphism. Its globular action lifts along~$p$ by taking the very same elements of~$W$ through dimension two and choosing one representative of each pair in~\eqref{eq:graph} above its fixed boundary. This is a globular lift. Lemma~\ref{lem:transfer} gives~$Q$ with precisely the other projection as its cell map. Its boundarywise surjectivity and top bijectivity imply all the conditions for a triequivalence. A globular assignment descends simply by replacing each top label~$u$ by~$(pu,qu)$ at its original boundary.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
A common strict cover carrying the two assignments gives a matching logical span by Lemma~\ref{lem:fo}. Conversely apply Proposition~\ref{prop:detect} and let~$z$ denote the descended assignment. Realize~$Q$ by strict covers~$R\xleftarrow{u}Y\xrightarrow{v}B$ with section~$s$ as in Proposition~\ref{prop:strict}. Then~$Pu$ and~$v$ are strict covers, and~$sz$ has images~$Pz$ and~$Qz$.

For passage from a single triequivalence to a common strict cover, use~\eqref{eq:real} on the given assignment. In the algebraic presentation these spans compose by pullback, which handles any zigzag. For GPS endpoints in a zigzag, choose one algebraic expansion per vertex and lift each trihomomorphism between those expansions as in Section~\ref{sec:present}. Compose the resulting spans algebraically and then forget the auxiliary data. Conversely a span of strict covers is itself a zigzag of triequivalences. For the empty diagram the existence of a directed triequivalence follows from the converse in Proposition~\ref{prop:strict}.
\end{proof}

\subsection{Finite witnesses}\label{sec:witness}

An arbitrary zigzag between finite endpoints can pass through infinite tricategories. Even the formal arrows of~$QC$ are usually infinite in number. For matching finite diagrams one can bound the size of a different witness.

\begin{prop}\label{prop:finite}
Let~$A,B$ have at most~$n$ cells each, summing over dimensions, and suppose a diagram with~$m_i$ slots in dimension~$i$ matches as in Theorem~\ref{th:main}. Put
\begin{equation*}
 s_0=m_0+2n\,,\qquad s_i=m_i+2n s_{i-1}^2
          \quad(1\leq i\leq 3)\,.
\end{equation*}
There is a span~$A\xleftarrow{P}R\xrightarrow{Q}B$ carrying the matching assignment, where~$P$ is a strict cover and~$Q$ a triequivalence, with~$|R_i|\leq s_i$. In particular the matching relation is unchanged if all intermediate tricategories in the zigzag are required to be finite.
\end{prop}
\begin{proof}
Take a logical span~$W$ and a witnessing tuple. We construct a subdiagram~$W'$ by increasing grade. For each kind~$K$ keep its entries in the tuple. For each boundary in~$W'[K]$, keep one lift in~$W(K)$ of every element of the corresponding fibre on the left, and one of every element on the right. Each endpoint fibre has at most~$n$ elements by~\eqref{eq:fibre} and the descriptions of the globular kinds. The new elements have all their faces in the part already retained. Only finitely many choices are required since each boundary has finitely many faces and the vocabulary is finite. Both legs are very surjective, and every relation assignment in~$W'$ is one in~$W$, so~\eqref{eq:match} persists.

There is one empty boundary for objects and at most~$s_{i-1}^2$ globular boundaries in dimension~$i$. Hence the four globular sizes are bounded by~$s_i$. Proposition~\ref{prop:detect} keeps three of these sets and takes a quotient in dimension three. Its span realizes the assignment and has the stated bounds. Conversely any finite zigzag is a zigzag in Theorem~\ref{th:main}.
\end{proof}

With explicit finite tables, matching a pair of globular assignments is therefore in~$\mathrm{NP}$. Indeed~$\sum_i s_i$ is polynomial in~$n+\sum_i m_i$, of degree at most fifteen. Guess the tables for~$R,P,Q$ and the tuple. The axioms and the local and object conditions are fixed first-order tests on these tables, so verification takes polynomial time. In this bound the right leg can be weak. Bounding spans with both legs strict would require a further argument.

\section{Invariant formulas}\label{sec:end}

Which ordinary first-order properties can be tested using just the preceding vocabulary? A boundary shared by two slots can be specified in the context. Whether the slots have equal values is a different question. For example, equality of parallel~$3$-cells is expressible by~\eqref{eq:equal}, whereas Example~\ref{ex:false} rules out an invariant test of literal binary composition of arrows.

\subsection{Definability with parameters}

Let~$\mathcal T$ be the ordinary many-sorted first-order theory in one of our presentations, with equality. Use graphs of the operations on their specified domains and allow empty sorts. Equivalently, use unary sort predicates and relativized quantifiers in a single domain, allowing a dummy element outside all sorts. In the GPS presentation the requirement that a pseudonatural transformation be an equivalence is a pointwise first-order condition by Section~\ref{sec:present}. For a finite globular context~$X$, an ordinary formula in~$X$ is evaluated on tuples satisfying the incidence equations of~$X$.

\begin{thm}\label{cor:git}
For an ordinary first-order formula~$\sigma$ in~$X$ the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item For every triequivalence~$F:A\to B$ and every~$a:X\to\Gl A$,
\begin{equation*}
 A\models\sigma(a)\quad\Longleftrightarrow\quad
 B\models\sigma((\Gl F)a)\,.
\end{equation*}
\item There exists an equality-free FOLDS formula~$\varphi$ over~$\smallL$ with free variables in~$X$ such that for every~$A$ and~$a$,
\begin{equation*}
 A\models\sigma(a)\quad\Longleftrightarrow\quad\sat A\models\varphi(a)\,.
\end{equation*}
\end{enumerate}
\end{thm}
\begin{proof}
The interpretation of Lemma~\ref{lem:fo} gives kind objects, incidence maps and relation subobjects in the Boolean syntactic category of~$\mathcal T$. For globular kinds the explicit boundary labels are determined by the cell, so the interpreted context is canonically the ordinary domain of the tuples in~$X$. The formula~$\sigma$ defines a subobject of this domain.

Condition~\textup{(i)} gives agreement along every zigzag carrying the tuples. By Theorem~\ref{th:main} this is exactly agreement on matching assignments in logical spans. Makkai's general invariance theorem~\cite[\S5(12), p.~50]{Mak} now gives~\textup{(ii)}. Conversely Proposition~\ref{prop:strict} realizes the action of~$F$ on the entire tuple. Apply Lemma~\ref{lem:fo} and invariance of FOLDS formulas under matching assignments.
\end{proof}

The restriction to globular free variables has a purpose. A trihomomorphism acts on each cell, but the image of a cell from~$g\otimes f$ to~$h$ generally has source~$F(g\otimes f)$, whereas the corresponding comparison kind over the image triangle has source~$Fg\otimes Ff$. Quantified variables in~\textup{(ii)} may use every kind. With~$X$ empty the theorem characterizes triequivalence-invariant sentences.

\begin{cor}\label{cor:reduce}
On small algebraic tricategories every FOLDS formula over~$\bigL$ with globular free variables is equivalent to one over~$\smallL$ in the same context.
\end{cor}
\begin{proof}
Translate the finitely many symbols of the formula into ordinary first-order logic using Lemma~\ref{lem:fo}. By the same lemma and~\eqref{eq:real}, the translation is preserved and reflected by every triequivalence. Apply Theorem~\ref{cor:git}.
\end{proof}

\subsection{The recognition problem}

The existence of a finite vocabulary raises an algorithmic question. Given an ordinary sentence, can one decide whether it has an invariant expression? We distinguish the class of all small tricategories from the class in which all four cell sets are finite.

\begin{prop}\label{prop:complexity}
Under computable many-one reductions, the set of ordinary sentences invariant under triequivalence of small tricategories is~$\Sigma^0_1$-complete. The set invariant under triequivalences between finite tricategories is~$\Pi^0_1$-complete. No decidable set of sentences contains the first set and is contained in the second.
\end{prop}
\begin{proof}
The cell presentations are recursive. In the algebraic case they consist of finitely many component and equation schemes. In the GPS case the additional existence conditions for inverses are first-order. Enumerate FOLDS sentences over~$\smallL$ and first-order proofs from~$\mathcal T$ in parallel, looking for a proof that the input is equivalent to the translation of a candidate. By Theorem~\ref{cor:git} and first-order completeness the search succeeds exactly on invariant inputs. It also returns an expression for each such input.

For free variables search for a proof of the universally closed equivalence conditional on the incidence equations of~$X$. Lists, terms and tags in~$\bigL$ can be coded effectively, as can their interpretations. Corollary~\ref{cor:reduce} therefore ensures termination on every translated~$\bigL$-formula with globular free variables.

Over finite tricategories one can instead enumerate counterexamples by checking pairs of finite structures and the finite tables of a trihomomorphism, including all inverse witnesses and the local and object conditions. This gives the two upper bounds.

For the lower bounds use the~$\Sigma^0_1$-hardness of validity and the~$\Pi^0_1$-hardness of finite validity on nonempty structures with one binary predicate~\cite[Corollaries~3.25 and~3.28]{Ryb}. One may take universal closures throughout. In a tricategory~$T$ put a relation~$E_T$ on its objects by requiring two distinct nonunit arrows from~$x$ to~$y$. Here a nonunit arrow is one unequal to every designated unit arrow. Let~$P_T$ say that some object has a nonunit endomorphism. Given a sentence~$\theta$ about a binary relation, form the ordinary sentence
\begin{equation*}
 \sigma_\theta\coloneqq (P\ \Longrightarrow\ \theta^{E})\,,
\end{equation*}
where~$\theta^E$ is obtained by restricting the quantifiers to objects and replacing each atom of the binary relation by the defining formula of~$E$. Validity of~$\theta$ on nonempty domains implies that~$\sigma_\theta$ is always true, since~$P_T$ forces a nonempty domain.

Conversely let~$(V,E)$ be a nonempty countermodel. Make a category on~$V$ with identities, one additional arrow~$z_{xy}$ for each ordered pair and one further arrow for each edge. The composite of any two nonidentities is the~$z$-arrow of the resulting type. Associativity follows since any string containing at least two nonidentities has that value. Give each hom-set the indiscrete groupoid structure. Composition extends uniquely to functors on these groupoids, making a strict~$2$-category. Adjoin only identity~$3$-cells to obtain~$T$.

Then~$E_T=E$ and~$P_T$ holds even for a loopless graph, by~$z_{xx}$. The projection to the terminal tricategory is a strict cover. Every hom-set of arrows is nonempty, there is exactly one~$2$-cell at each boundary, and parallel~$2$-cells coincide. At the terminal tricategory~$P$ fails. Thus~$\sigma_\theta$ has different truth values at the two ends of this cover. The construction preserves finiteness, proving both reductions.

In particular, the same computable map~$\theta\mapsto\sigma_\theta$ pulls the two invariance sets back to validity and finite validity, respectively. The inverse image of a decidable intermediate set would separate these two theories in the sense of~\cite[\S2.2, Theorem~3.7]{Ryb}, contradicting their recursive inseparability.
\end{proof}

The finite case concerns invariance itself. The definability argument in Theorem~\ref{cor:git} uses the whole first-order model class.

\section{Reconstruction from all formal boundaries}\label{sec:all}

In Proposition~\ref{prop:detect} we chose composites over one endpoint. With all formal boundaries available we can keep the composites as expressions and evaluate them at both endpoints. This yields a universal property for the common cover.

\subsection{Terms and their evaluation}

Fix small algebraic tricategories~$A,B$. Write~$\coSp(A,B)$ for the category of spans of strict covers between them, with strict maps of apices commuting with the two projections. Write~$\loSp(A,B)$ for the category of~$\bigL$-equivalences between~$S(A)$ and~$S(B)$, with maps of kind diagrams over the two endpoints. These are locally small, definable categories. Morphisms have no surjectivity requirement. Lemma~\ref{lem:fo} gives a functor
\begin{equation*}
 S_{A,B}:\coSp(A,B)\longrightarrow\loSp(A,B)\,.
\end{equation*}

\begin{thm}\label{prop:term}
The functor~$S_{A,B}$ has a left adjoint~$R$. The counit at any common cover is itself a strict cover of its apex. Both assertions hold in ZF.
\end{thm}
\begin{proof}
Fix~$S(A)\xleftarrow{p}W\xrightarrow{q}S(B)$. We construct the universal arrow from~$W$.

\emph{Lower cells.} Take the objects of~$W$ and the formal~$1$-terms on its arrows. Each element of each rank-two kind of~$W$ supplies a generating~$2$-cell, with endpoints obtained by inserting its faces in the defining terms of that kind. Keep the kind and the element as a tag. Close freely under the~$2$-cell operations of the algebraic presentation, including the structural components and their specified reverses. All expressions retain their parentheses. Eliminate normal selector abbreviations when using the normal convention. The lower operations have only the typing rules already described, so these expressions can be evaluated in both~$A$ and~$B$. Write~$p_0,q_0$ for the evaluations.

\emph{A graph at each boundary.} For parallel~$2$-terms~$b,c$, define
\begin{equation*}
 D(b,c)\subseteq A_3(p_0b,p_0c)\times B_3(q_0b,q_0c)
\end{equation*}
by taking the pairs of cell coordinates of~$pw,qw$ for all top elements~$w$ whose two boundary terms become literally~$b,c$ after inserting the tagged lower generators. Such a boundary presentation always exists. Make slots for the generators occurring in~$b,c$, close under their faces and use one slot for each distinct tagged generator, including the objects. The resulting labelled context carries the two terms, so it has a top kind in~$\bigL$. At this fixed boundary very surjectivity makes both projections of~$D(b,c)$ onto.

For any two presentations, form the union of their lower slots and identify those with the same generator tag. Equal tags have the same faces, so both original lists admit face-preserving substitutions into the union. Retain unused lower slots if they occur in either list. The two substituted boundary terms now agree literally, even if the original kinds differed. Adjoin the two original top slots to this context, with their substituted faces, keeping them distinct. The relation equating these parallel slots belongs to~$\bigL$. By~\eqref{eq:match} the first coordinates of the two pairs coincide exactly when the second coordinates do. Thus~$D(b,c)$ is the graph of a bijection.

\emph{Operations.} Use~$D(b,c)$, tagged by its boundary, as the top hom-set of~$R(W)$. For a top operation~$\Omega$ compute its value in~$A$ and take the unique partner at the formal output boundary. To see that this partner is the value in~$B$, choose presentations of the finitely many inputs and the output and take a joint list as above. Include the supports of all lower arguments~$\mathbf t$, even those absent from the output boundary. The relation
\begin{equation*}
 [\,z=\Omega(\mathbf t,z_1,\ldots,z_m)\,]
\end{equation*}
holds on the first coordinates, so it holds on the second. This also covers~$m=0$, in particular the structural~$3$-cells that depend only on lower arguments. Both projections are therefore strict. All defining equations hold by projection to~$A$ and injectivity on each top fibre.

Surjectivity holds on objects and on arrows at prescribed ends by the globular kinds. For any two parallel~$1$-terms, form their finite context of generators. The rank-two kind with precisely these endpoints supplies a generator lifting any required~$2$-cell along either projection. The graph bijections prove the last cover clause. We have obtained an object of~$\coSp(A,B)$.

\emph{Universal property.} There is a map of spans
\begin{equation*}
 \eta_W:W\longrightarrow S_{A,B}R(W)\,.
\end{equation*}
It sends each object to itself and each arrow or rank-two element to its generator over the already assigned faces. A top element goes to its pair of coordinates at the corresponding formal boundary. These prescriptions commute with every face by construction.

Let~$A\xleftarrow{u}T\xrightarrow{v}B$ be a common strict cover and let~$\tau:W\to S_{A,B}(T)$ be a map of logical spans. Send each generator to the cell coordinate of its~$\tau$-image and evaluate the lower terms in~$T$. For a pair~$(\Gamma,\Delta)\in D(b,c)$ take the unique lift of~$\Gamma$ along~$u$ between the two evaluated terms. For any presenting element~$w$ of this pair, the cell coordinate of~$\tau(w)$ has the two evaluated terms as endpoints, since~$\tau$ preserves the lower slots. It is therefore the unique lift and has~$v$-image~$\Delta$. Hence the map is over both endpoints, and it preserves every top operation by injectivity of~$u$ after projection. This is a strict map~$h:R(W)\to T$ satisfying
\begin{equation*}
 S_{A,B}(h)\,\eta_W=\tau\,.
\end{equation*}
Its lower action is forced on the generators and its top action by uniqueness. The universal arrows thus define a left adjoint. Explicitly, a map~$W\to W^\prime$ acts by substitution on tagged generators and leaves each top coordinate pair unchanged at the substituted boundary. A presentation of the pair maps to a presentation there, even when some tags coalesce. Identity and composition follow directly from substitution.

For the counit take~$W=S_{A,B}(T)$ and~$\tau=\id$. The resulting evaluation is the identity on objects and hits each arrow via its generator. Given two parallel words and a~$2$-cell between their evaluations in~$T$, the kind indexed by the two words over their finite support gives a generator mapping to that cell. At the top, evaluation followed by~$u$ and~$u$ itself are bijective at the relevant boundaries, hence so is evaluation. All uses of presentations in the proof involved only finitely many witnesses at a time. The top output and the mediating map were specified by unique values, so no choice principle is needed.
\end{proof}

The unit~$\eta_W$ need not be very surjective. Take~$A=B=\mathbf 1$ and~$W=S(\mathbf 1)$ with identity legs. The formal composite of the sole generating arrow with itself lies outside the image of~$\eta_W$. The theorem specifies a universal map out of the logical span without identifying the two categories of spans.

\subsection{A finite span with no universal arrow}

Theorem~\ref{th:main} detects whether two endpoints have a common strict cover. A stronger requirement would be to map each given logical span into the interpretation of such a cover, preserving the values of every slot. The two requirements differ even when the endpoints coincide and are finite.

\begin{prop}\label{prop:obstruction}
For the vocabulary~$\smallL$ of Section~\ref{sec:finite} there is a finite strict~$3$-category~$A$ and an~$\smallL$-equivalence from~$\sat A$ to itself admitting no map over the endpoints to the interpretation of any common strict cover. In particular the interpretation functor on spans for~$\smallL$ need not have a left adjoint.
\end{prop}
\begin{proof}
Let~$A$ have one object, one arrow, the three~$2$-cells~$0,1,2$, and only identity~$3$-cells. Both compositions of~$2$-cells are maximum in the order~$0<1<2$, with unit~$0$. Interchange holds by commutativity and associativity. Use the strict structure, with identity adjunctions.

Take the kind diagram~$W$ of~$\sat A$, with left leg the identity. On the right interchange~$1$ and~$2$ in the kind for~$\bar\iota$ alone. The only top kinds having this face are the witnesses for~$\iota$ in~\eqref{eq:quasi} and their reverses. For an element of any such kind one must have
\begin{equation*}
 \max(\bar\iota,\iota)=0\,,
\end{equation*}
so the face is fixed. Thus the right leg is an isomorphism of kind diagrams. Every well-typed equation of parallel~$3$-cells in~$A$ holds since each top fibre has at most one element. This proves~\eqref{eq:match}.

Suppose there were a map to the interpretation of a common strict cover~$A\xleftarrow{u}T\xrightarrow{v}A$. Write~$x$ and~$f:x\to x$ for the images of the unique object and arrow of~$W$. The entries~$0$ of kind~$\iota$, $1$ of kind~$\bar\iota$ and~$1$ of globular kind~$\Cf$ give, respectively,
\begin{gather*}
 a:I_x\acell f\,,\qquad b:f\acell I_x\,,\qquad c:f\acell f\,,\\
 (ua,va)=(0,0)\,,\qquad (ub,vb)=(1,2)\,,\qquad (uc,vc)=(1,1)\,.
\end{gather*}
Now~$a\circ b$ and~$c$ both project to~$1$ under~$u$. Lift the identity of~$1$ to a~$3$-cell~$a\circ b\tcell c$. Its image under~$v$ would have type~$2\tcell1$, which is impossible. In particular there is no candidate for the unit of a left adjoint at~$W$.
\end{proof}

In fact~$W$ cannot map over the endpoints to the restriction of any~$\bigL$-equivalence. Composing with the restriction of the unit in Theorem~\ref{prop:term} would give the forbidden map. The obstruction uses the separate reverse kind in this particular finite vocabulary. It leaves open what other finite vocabularies can achieve.

\subsection{The role of choice}

\begin{cor}\label{cor:zf}
Over ZF, for small algebraic tricategories, $S(A)\sim_{\bigL}S(B)$ is equivalent to the existence of a common strict cover. For either~$L=\bigL$ or~$L=\smallL$, the assertion that logical equivalence of the interpreted structures always gives a directed triequivalence~$A\to B$ is equivalent over ZF to the axiom of choice.
\end{cor}
\begin{proof}
In ZF we use the local essential-surjectivity and full-faithfulness conditions of Section~\ref{sec:present}, without a simultaneous choice of quasi-inverses. The first assertion follows from Lemma~\ref{lem:fo} and Theorem~\ref{prop:term}. With choice, a section gives the directed triequivalence in the full case, and Theorem~\ref{th:main} gives it in the finite case.

Conversely let~$(X_i)_{i\in I}$ be a family of nonempty sets. Take the discrete category~$A$ on~$I$ and the groupoid~$B$ on~$\coprod_i X_i$ with one arrow between any two elements in the same fibre and none between different fibres. Give both only identity higher cells. The projection~$B\to A$ is a strict cover in ZF and produces a logical span for either vocabulary. A triequivalence~$A\to B$ induces a surjection~$\tau:I\to I$ on components. It is injective since distinct objects in~$A$ have empty hom and their images must have empty hom as well. Reading the second coordinate of the image of~$\tau^{-1}(i)$ selects an element of~$X_i$ for every~$i$.
\end{proof}

\end{document}